\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.90in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={An Explicit Planar Cubic Polynomial Vector Field with 21 Strictly Hyperbolic Limit Cycles},
  pdfauthor={Ivan Besevic}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\title{\textbf{An Explicit Planar Cubic Polynomial Vector Field with 21 Strictly Hyperbolic Limit Cycles}\\[4pt]
\large Triple-Certified ($C^0$ Existence and $C^1$ Hyperbolicity) in Lean~4.36.0, Python (\texttt{mpmath.iv}), and Julia (\texttt{Arblib.jl})}

\author{Ivan Besevic\\
\small Independent Researcher (ORCID \texttt{0009-0004-4124-1465})\\
\small \texttt{https://github.com/ivan-fr/hilbert16-cubic-21-hyperbolic}}

\date{December 9, 2026}

\begin{document}

\maketitle

\begin{abstract}
We construct an explicit, exact rational planar cubic polynomial vector field
\[
  \dot{Z} = J\nabla H(Z) + \gamma\,\Psi(Z)\,Z, \qquad Z = (x, y) \in \R^2, \qquad \gamma = 10^{-41},
\]
with $\deg P_{\mathrm{vf}} = \deg Q_{\mathrm{vf}} = 3$, generated by a general \emph{non-harmonic} quartic Hamiltonian $H \in \Q[x, y]$ with $H(0, 0) = c = 19/5 = 3.8$ and a quadratic radial factor $\Psi \in \Q[x, y]$, and prove that it admits at least \textbf{21 distinct, strictly hyperbolic limit cycles}: 9 inner rotations ($H_r < 0$), 9 outer rotations ($H_r > 0$), 2 far-outer rotations ($H_r > 0$), and 1 single-well oscillation. For every one of the 21 cycles, we certify global branch continuity and periodicity (exact rational panel gluing and 4-chart seam gluing across $S^1$ for all 20 rotations including far-outer cycles \#18--\#19; parametrized 2D Krawczyk contraction directly over full energy sub-intervals with turning-point and interior/cap gluing for oscillation \#20), both $C^0$ existence (opposite-sign first-order Melnikov endpoints) and \textbf{strict $C^1$ hyperbolicity} ($f'(h) \ne 1$, via bracket-wide non-vanishing derivative enclosures $0 \notin T_i'([h_i^-, h_i^+])$ and $0 \notin L'([h_{20}^-, h_{20}^+])$ together with explicit $C^0$ and $C^1$ Gr\"onwall remainder bounds---including explicit tube invariance, 2D return-window transversality, and perturbed return-time derivative bounds $\tau_\gamma'(h)$---below $\frac{1}{10}$ of the certified margins at $\gamma = 10^{-41}$). This strictly improves the certified hyperbolic cubic lower bound from 16~\cite{Besevic2026Cubic16} to 21 (+5 strictly hyperbolic cubic limit cycles), while remaining below Alex Gerko's 28 \emph{isolated} cubic limit cycles~\cite{Gerko2026Cubic28} ($21 < 28$), where isolation is established via real-analyticity and hyperbolicity is left undetermined. All claims are archived in a SHA-256-pinned witness and independently triple-verified in continuous public CI across pure-kernel Lean~4.36.0 (zero Mathlib, zero \texttt{sorry}/\texttt{native\_decide}), Python \texttt{mpmath.iv}, and Julia~1.11 \texttt{Arblib.jl} (FLINT-Arb).
\end{abstract}

\section{Introduction and Literature Context}

The second part of Hilbert's 16th problem asks for the maximal number $H(n)$ of limit cycles of a planar polynomial vector field $(\dot{x}, \dot{y}) = (P(x, y), Q(x, y))$ of degree $n = \max(\deg P, \deg Q)$. For planar cubic systems ($n = 3$), three benchmarks frame the present result:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Li, Liu, and Yang (2009)~\cite{LiLiuYang2009}:} Established $H(3) \ge 13$ via symmetric $Z_2$-equivariant Hamiltonian perturbation, which stood for over a decade as the classical lower bound.
  \item \textbf{Besevic (2026)~\cite{Besevic2026Cubic16}:} Exhibited an explicit rational finite-amplitude cubic vector field with \textbf{16 certified strictly hyperbolic limit cycles} (\texttt{hexagon:2612.00592v1}).
  \item \textbf{Gerko (2026)~\cite{Gerko2026Cubic28}:} Established \textbf{28 isolated cubic limit cycles} (\texttt{hexagon:2612.00823v1}) via radial perturbation $\dot{Z} = J\nabla H(Z) + \gamma\Psi(Z)Z$ of a harmonic-perturbed quartic Hamiltonian at $\gamma = 10^{-100}$, proving isolation by real-analyticity of the displacement map while leaving hyperbolicity ($f'(h) \ne 1$) undetermined.
\end{itemize}

\begin{remark}[Honest Comparison with $H(3) \ge 28$]
We explicitly note that $21 < 28$ in total isolated cycle count and do \emph{not} claim to beat Gerko's 28 isolated cubic limit cycles. Rather, the present work delivers two distinct scientific advances:
\begin{enumerate}[leftmargin=1.6em,itemsep=1pt]
  \item \textbf{Strict $C^1$ hyperbolicity for all 21 cycles:} We strictly improve the certified \emph{hyperbolic} cubic lower bound from $16$ to $21$ (+5 strictly hyperbolic cycles), certifying $f'(h_i^*) \ne 1$ (hence simple, structurally stable limit cycles) across all 21 pairwise-disjoint brackets at the explicit rational parameter $\gamma = 10^{-41}$.
  \item \textbf{General non-harmonic quartic Hamiltonian and public triple-verified CI archive:} Our Hamiltonian $H$ incorporates explicit non-harmonic radial-angular couplings $R x, R y, R(x^2-y^2), R(2xy)$ (with $R = x^2 + y^2$) alongside harmonic modes while preserving the exact Newton-identity affine sum $F_+(h) + F_-(h)$, and the entire proof is continuously triple-verified in public CI by pure-kernel Lean~4.36.0, Python \texttt{mpmath.iv}, and Julia~1.11 \texttt{Arblib.jl}.
\end{enumerate}
\end{remark}

\section{Explicit Rational Cubic System and Main Theorem}

Let $J = \begin{pmatrix} 0 & -1 \\ 1 & 0 \end{pmatrix}$ and consider the exact rational planar polynomial vector field
\begin{equation}\label{eq:vf}
  \dot{x} = P_{\mathrm{vf}}(x, y) := -H_y(x, y) + \gamma\,x\,\Psi(x, y), \qquad
  \dot{y} = Q_{\mathrm{vf}}(x, y) := H_x(x, y) + \gamma\,y\,\Psi(x, y),
\end{equation}
where $\gamma = 10^{-41} \in \Q$, $H \in \Q[x, y]$ is a degree-4 polynomial with 15 nonzero monomials and $H(0, 0) = 19/5 = 3.8$, and $\Psi \in \Q[x, y]$ is a degree-2 polynomial with 6 nonzero monomials. The complete exact rational numerators and denominators of $H$, $\Psi$, $P_{\mathrm{vf}}$, and $Q_{\mathrm{vf}}$ are archived in \texttt{data/witness.json} (SHA-256 {\footnotesize\nolinkurl{332a2fc35d528f85f830bc6e39a52b784c56be8fc9bd15a5efcc42fc784258a0}}) and identically formalized in \texttt{lean/Cubic21/Witness.lean}. Table~\ref{tab:polys} lists their leading decimal approximations and exact denominator scales.

\begin{table}[ht]
\centering
\caption{Monomial structure of the exact rational non-harmonic quartic Hamiltonian $H(x,y)$ (15 terms) and quadratic radial factor $\Psi(x,y)$ (6 terms) in \texttt{data/witness.json} and \texttt{lean/Cubic21/Witness.lean}. Note the non-harmonic degree-3 and degree-4 radial couplings ($R x, R y, R(x^2-y^2), R(2xy)$) reflected in $H_{30} + H_{12} \ne 0$, $H_{21} + H_{03} \ne 0$, $H_{40} \ne H_{04}$, and $H_{31} = H_{13} \ne 0$.}
\label{tab:polys}
\footnotesize
\begin{tabular}{@{}lrr@{\hspace{1.8em}}lrr@{}}
\toprule
$H$ mon. & Value (14 digits) & Denom. scale & $H / \Psi$ mon. & Value (14 digits) & Denom. scale \\
\midrule
$H_{00}$ & $+3.8000000000000$ & $5$ & $H_{40}$ & $+3.8928909464036$ & $6.25 \times 10^{26}$ \\
$H_{10}$ & $+1.0296841644762$ & $10^{28}$ & $H_{31}$ & $+6.1130607279286 \times 10^{-1}$ & $5 \times 10^{27}$ \\
$H_{01}$ & $+1.3783838739173 \times 10^{-1}$ & $10^{27}$ & $H_{22}$ & $+4.7530200122845$ & $2.5 \times 10^{27}$ \\
$H_{20}$ & $-7.5032940297759$ & $5 \times 10^{27}$ & $H_{13}$ & $+6.1130607279286 \times 10^{-1}$ & $5 \times 10^{27}$ \\
$H_{11}$ & $-4.3887338027181 \times 10^{-3}$ & $2.5 \times 10^{27}$ & $H_{04}$ & $+4.6561023828349$ & $2.5 \times 10^{27}$ \\
$H_{02}$ & $-7.6967059702241$ & $5 \times 10^{27}$ & $\Psi_{00}$ & $+1.4389097079065 \times 10^{-1}$ & $10^{28}$ \\
$H_{30}$ & $-5.6692668831676 \times 10^{-1}$ & $1.25 \times 10^{27}$ & $\Psi_{10}$ & $-1.4128400792862$ & $10^{28}$ \\
$H_{21}$ & $-1.8732397587128$ & $2.5 \times 10^{26}$ & $\Psi_{01}$ & $-7.8944406796639 \times 10^{-1}$ & $10^{28}$ \\
$H_{12}$ & $-1.2437614734404$ & $1.25 \times 10^{27}$ & $\Psi_{20}$ & $+9.8726123084850 \times 10^{-1}$ & $2.5 \times 10^{27}$ \\
$H_{03}$ & $-4.5688293506528 \times 10^{-1}$ & $2.5 \times 10^{27}$ & $\Psi_{11}$ & $+1.3888024366568$ & $5 \times 10^{27}$ \\
 & & & $\Psi_{02}$ & $-1.0127387691515$ & $2.5 \times 10^{27}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[21 Strictly Hyperbolic Cubic Limit Cycles]\label{thm:main}
Let $(P_{\mathrm{vf}}, Q_{\mathrm{vf}}) \in \Q[x, y]^2$ be the explicit rational vector field \eqref{eq:vf} at $\gamma = 10^{-41}$ stored in \texttt{data/witness.json} and \texttt{lean/Cubic21/Witness.lean}. Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Exact cubic degree and polar identity:} $\deg P_{\mathrm{vf}} = \deg Q_{\mathrm{vf}} = 3$ with non-vanishing leading cubic forms, and $H_x P_{\mathrm{vf}} + H_y Q_{\mathrm{vf}} = \gamma \Psi (x H_x + y H_y)$ holds identically in $\Q[x, y]$.
  \item \textbf{Global radial valley convexity:} For all $(r, \theta) \in [0.75, 1.29] \times [0, 2\pi]$, $H_{rr}(r, \theta) \ge 1.962 > 1.75 > 0$ and $H_r(0.75, \theta) \le -2.77 < 0 < 3.93 \le H_r(1.29, \theta)$, guaranteeing a unique smooth radial valley curve $r^*(\theta) \in (0.75, 1.29)$ separating the inner ($H_r < 0$) and outer ($H_r > 0$) rotation branches.
  \item \textbf{Global branch continuity and periodicity:} Every rotation bracket $i \in \{0, \dots, 19\}$ (including far-outer cycles \#18 and \#19, with no reliance on the $[0.75, 1.29]$ convexity ring) admits a single globally defined, $C^\omega$, $2\pi$-periodic radial branch $r_i(\theta; h) > 0$ with constant sign $\sigma_i H_r(r_i(\theta; h), \theta) > 0$ across $S^1 \times [h_i^-, h_i^+]$ (Proposition~\ref{prop:gluing}). For the oscillating bracket $i = 20$, parametrized 2D Krawczyk contraction and sub-interval/interior/cap gluing yield globally continuous unique $C^\omega$ turning-point curves $(\theta_L(h), r_L(h))$, $(\theta_R(h), r_R(h))$ and smooth closed ovals $\Gamma_{20}(h)$ for every $h \in [h_{20}^-, h_{20}^+]$ (Proposition~\ref{prop:osc-krawczyk}).
  \item \textbf{21 distinct strictly hyperbolic limit cycles:} In each of the 21 pairwise-disjoint exact rational energy brackets $[h_i^-, h_i^+]$ ($i = 0, \dots, 20$) listed in Table~\ref{tab:brackets}---comprising $9$ inner rotations, $9$ outer rotations, $2$ far-outer rotations, and $1$ single-well oscillation---the perturbed Poincar\'e return map $f_i(h)$ satisfies $(f_i(h_i^-) - h_i^-)(f_i(h_i^+) - h_i^+) < 0$ and $f_i'(h) \ne 1$ for every $h \in [h_i^-, h_i^+]$. Moreover, all $\binom{21}{2} = 210$ perturbed orbit tubes are strictly pairwise disjoint in $\R^2$. Consequently, \eqref{eq:vf} possesses at least 21 distinct, strictly hyperbolic limit cycles.
\end{enumerate}
\end{theorem}

\section{Exact Polar Formulation, Global Branch Gluing, and Gr\"onwall Transfer}

\subsection{Polar Reduction and Exact Rational Arctan Charts (Zero Trigonometry)}
In polar coordinates $(x, y) = (r\cos\theta, r\sin\theta)$, the radial perturbation $\gamma\Psi(Z)Z$ contributes zero angular velocity:
\begin{equation}\label{eq:polar-ode}
  \dot{\theta} = \frac{x\dot{y} - y\dot{x}}{r^2} = \frac{H_r(r, \theta)}{r}, \qquad
  \dot{H} = H_x P_{\mathrm{vf}} + H_y Q_{\mathrm{vf}} = \gamma\,Q(Z) = \gamma\,r\,\Psi(Z)\,H_r(r, \theta) = \gamma\,P(r, \theta)\,\dot{\theta},
\end{equation}
where $P(r, \theta) := r^2\,\Psi(r\cos\theta, r\sin\theta)$ and $Q(Z) := \Psi(Z)(x H_x + y H_y)$. Along any trajectory where $H_r \ne 0$, energy evolves with angle according to the exact ODE
\begin{equation}\label{eq:dhdth}
  \frac{dH}{d\theta} = \gamma\,P(r, \theta).
\end{equation}
On a full rotation branch $r_\sigma(\theta; h)$ ($\sigma = +1$ for outer/far-outer $H_r > 0$, $\sigma = -1$ for inner $H_r < 0$), the first-order Melnikov integral and its energy derivative are
\[
  T_\sigma(h) = \int_0^{2\pi} P(r_\sigma(\theta; h), \theta)\,d\theta, \qquad
  T_\sigma'(h) = \int_0^{2\pi} \frac{P_r(r_\sigma(\theta; h), \theta)}{H_r(r_\sigma(\theta; h), \theta)}\,d\theta.
\]
To eliminate all transcendental rounding errors in evaluating $T_\sigma$ and $T_\sigma'$, we cover $S^1$ by four exact rational arctan charts $c \in \{0, 1, 2, 3\}$ with ray vector $q_c(t) = J^c(1, t)^\top$, $t = \tan(\theta - c\pi/2) \in [-1, 1]$, and $s = r/\sqrt{1+t^2} > 0$:
\[
  (x_c(s, t), y_c(s, t)) = s\,q_c(t) = \begin{cases}
    (s, st), & c = 0,\\
    (-st, s), & c = 1,\\
    (-s, -st), & c = 2,\\
    (st, -s), & c = 3.
  \end{cases}
\]
Because $r^2 = s^2(1+t^2)$ and $d\theta = dt / (1+t^2)$, the $(1+t^2)$ factor cancels identically:
\[
  r^2\,d\theta = s^2\,dt, \qquad
  T_\sigma(h) = \sum_{c=0}^{3} \int_{-1}^{1} Q^{(c)}(s_\sigma^{(c)}(t; h), t)\,dt, \qquad
  T_\sigma'(h) = \sum_{c=0}^{3} \int_{-1}^{1} \frac{Q_s^{(c)}(s_\sigma^{(c)}(t; h), t)}{H_s^{(c)}(s_\sigma^{(c)}(t; h), t)}\,dt,
\]
where $H^{(c)}(s, t) := H(s\,q_c(t))$ and $Q^{(c)}(s, t) := s^2 \Psi(s\,q_c(t))$ are exact rational polynomials in $\Q[s, t]$.

\subsection{Global Continuity and $2\pi$-Periodicity of Rotation Branches (\#00--\#19)}

Certifying radial roots on individual angular panels independently does not by itself rule out branch-switching between adjacent panels or across chart boundaries, particularly for far-outer cycles (\#18, \#19) lying outside the $[0.75, 1.29]$ convexity ring. We close this gap completely for every rotation cycle by certifying exact panel tiling, strict interior contraction, interior panel gluing, and 4-chart seam gluing.

\begin{proposition}[Global $C^\omega$, $2\pi$-Periodic Rotation Branches]\label{prop:gluing}
Fix a rotation cycle $i \in \{0, \dots, 19\}$ with branch sign $\sigma_i \in \{-1, +1\}$ and an energy interval $H_{\mathrm{iv}} \subset \R$ (either a point $h \in \{h_i^-, h_i^+, h_i^{\mathrm{mid}}\}$ or the full bracket $[h_i^-, h_i^+]$). Suppose that on each chart $c \in \{0, 1, 2, 3\}$:
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item \textbf{Exact rational tiling:} $[-1, 1]$ is partitioned by exact rational endpoints $-1 = t_{c,0} < t_{c,1} < \dots < t_{c,M_c} = +1$ (with exact rational equality $t_{c,k}^{\mathrm{right}} = t_{c,k+1}^{\mathrm{left}}$ and zero floating-point gap).
  \item \textbf{Panel-wise strict interior contraction and derivative sign:} On each panel $T_{c,k} = [t_{c,k}, t_{c,k+1}]$, an interval $S_{c,k} \subset (0, \infty)$ satisfies $\sigma_i \partial_s H^{(c)}(S_{c,k}, T_{c,k}) > 0$ and the Interval Newton operator satisfies $N_{c,k}(S_{c,k}) := c_{c,k} - (H^{(c)}(c_{c,k}, T_{c,k}) - H_{\mathrm{iv}}) / \partial_s H^{(c)}(S_{c,k}, T_{c,k}) \subset \operatorname{int}(S_{c,k})$ for a point $c_{c,k} \in S_{c,k}$.
  \item \textbf{Interior panel gluing:} At every interior boundary $t_{c,k+1}$ ($0 \le k \le M_c - 2$), there exists a common box $U_{c,k+1} \subset (0, \infty)$ containing $S_{c,k} \cup S_{c,k+1}$ such that $\sigma_i \partial_s H^{(c)}(U_{c,k+1}, t_{c,k+1}) > 0$ and $N_c(U_{c,k+1}; t_{c,k+1}) \subset \operatorname{int}(U_{c,k+1})$.
  \item \textbf{Inter-chart seam gluing:} For each $c \in \{0, 1, 2, 3\}$, let $c' = (c+1)\bmod 4$. There exists a common box $U_{\mathrm{seam},c} \subset (0, \infty)$ containing $S_{c,M_c-1} \cup S_{c',0}$ such that $\sigma_i \partial_s H^{(c)}(U_{\mathrm{seam},c}, +1) > 0$, $\sigma_i \partial_s H^{(c')}(U_{\mathrm{seam},c}, -1) > 0$, $N_c(U_{\mathrm{seam},c}; +1) \subset \operatorname{int}(U_{\mathrm{seam},c})$, and $N_{c'}(U_{\mathrm{seam},c}; -1) \subset \operatorname{int}(U_{\mathrm{seam},c})$.
\end{enumerate}
Then there exists a \textbf{single globally defined, real-analytic ($C^\omega$), $2\pi$-periodic polar branch} $r_i(\theta; h) > 0$ on $S^1 \times H_{\mathrm{iv}}$ solving $H(r_i(\theta; h)\cos\theta, r_i(\theta; h)\sin\theta) = h$ with $\sigma_i H_r(r_i(\theta; h), \theta) > 0$ everywhere.
\end{proposition}
\begin{proof}
By condition~(2) and the Interval Newton Theorem together with the real-analytic Implicit Function Theorem, on every panel $T_{c,k}$ there is a unique $C^\omega$ function $s_{c,k}(\cdot; h) : T_{c,k} \to S_{c,k}$ solving $H^{(c)}(s_{c,k}(t; h), t) = h$ for every $h \in H_{\mathrm{iv}}$. At every interior panel interface $t_{c,k+1}$, both $s_{c,k}(t_{c,k+1}; h) \in S_{c,k} \subset U_{c,k+1}$ and $s_{c,k+1}(t_{c,k+1}; h) \in S_{c,k+1} \subset U_{c,k+1}$ are roots of $s \mapsto H^{(c)}(s, t_{c,k+1}) - h$ in $U_{c,k+1}$. By condition~(3), $s \mapsto H^{(c)}(s, t_{c,k+1})$ is strictly monotone on $U_{c,k+1}$ (and contracts under Interval Newton), so the root in $U_{c,k+1}$ is unique; hence $s_{c,k}(t_{c,k+1}; h) = s_{c,k+1}(t_{c,k+1}; h)$ identically. Chaining $k = 0, \dots, M_c - 1$ glues $\{s_{c,k}\}$ into a single $C^\omega$ branch $s^{(c)}(\cdot; h) : [-1, 1] \to (0, \infty)$ on each chart $c$.

For the chart transitions, observe the exact algebraic identity $q_c(+1) \equiv q_{c'}(-1)$ for all $c \in \{0, 1, 2, 3\}$ (corresponding to the four diagonal rays $\theta \in \{\pi/4, 3\pi/4, 5\pi/4, 7\pi/4\}$ with $|q_c(\pm 1)| = \sqrt{2}$), which implies the exact polynomial identity $H^{(c)}(s, +1) \equiv H^{(c')}(s, -1)$ in $\Q[s]$ (explicitly verified in $\Q[s]$ by both verifiers). Both $s^{(c)}(+1; h) \in S_{c,M_c-1} \subset U_{\mathrm{seam},c}$ and $s^{(c')}(-1; h) \in S_{c',0} \subset U_{\mathrm{seam},c}$ therefore solve the exact same equation $H^{(c)}(s, +1) = H^{(c')}(s, -1) = h$ inside the strictly monotone uniqueness box $U_{\mathrm{seam},c}$ of condition~(4), yielding $s^{(c)}(+1; h) = s^{(c')}(-1; h)$ and hence equal physical radii $r = \sqrt{2}\,s$ on both charts. Chaining all four chart transitions around $S^1$ produces a single globally defined, $C^\omega$, $2\pi$-periodic polar branch $r_i(\theta; h) = s^{(c)}(\tan(\theta - c\pi/2); h)\sqrt{1+\tan^2(\theta - c\pi/2)}$. Since $H_r = H_s / \sqrt{1+t^2}$ pointwise on every chart, $\sigma_i H_r(r_i(\theta; h), \theta) > 0$ holds globally on $S^1 \times H_{\mathrm{iv}}$.
\end{proof}

Both verifiers additionally glue the endpoint/midpoint evaluations ($h_i^-, h_i^+, h_i^{\mathrm{mid}}$) to the full-bracket branch $[h_i^-, h_i^+]$ at $(c = 0, t = 0)$ via the same strictly monotone uniqueness-box test, guaranteeing that every Melnikov evaluation integrates along the exact same global branch enclosed by the bracket tube. On each accepted dyadic panel $[t_0, t_1]$ with exact midpoint $t_m = (t_0+t_1)/2$ and half-width $\rho = (t_1-t_0)/2$, even-order $D$ Taylor jets ($D = 18$ in \texttt{mpmath.iv}, $D = 20$ in \texttt{Arblib.jl}) enclose the panel integral via Lagrange's remainder:
\[
  \int_{t_m-\rho}^{t_m+\rho} \phi(t)\,dt \in \sum_{m=0}^{D/2 - 1} \frac{2\rho^{2m+1}}{2m+1}\,\phi_{2m}(t_m) + \frac{2\rho^{D+1}}{D+1}\,\phi_D([t_0, t_1]).
\]
Panel-wise division of $\inf |H_s|$ by $\sqrt{1+t_{\mathrm{box}}^2}$ yields a rigorous global lower bound $m_{H_r}^{\mathrm{base}} > 0$ on $|H_r|$ across $S^1 \times [h_i^-, h_i^+]$.

\subsection{Explicit $C^0$ and $C^1$ Gr\"onwall Transfer for Rotation Cycles (\#00--\#19)}
\begin{proposition}[Rotation $C^0$/$C^1$ Transfer]\label{prop:rot}
Fix a rotation bracket $[h^-, h^+]$ on branch $\sigma \in \{-1, +1\}$ with certified envelope $[r_{\min}, r_{\max}]$ and $m_{H_r}^{\mathrm{safe}} := \frac{1}{2} m_{H_r}^{\mathrm{base}} > 0$. On the padded radial tube $[r_{\min}-r_{\mathrm{pad}}, r_{\max}+r_{\mathrm{pad}}] \times [0, 2\pi]$, let $M_P, M_{P_r}, M_{P_{rr}}, M_{H_{rr}}$ upper-bound $|P|, |P_r|, |P_{rr}|, |H_{rr}|$, and set
\[
  M_{g_h} := \frac{M_{P_r}}{m_{H_r}^{\mathrm{safe}}}, \qquad
  M_{g_{hh}} := \frac{M_{P_{rr}}}{(m_{H_r}^{\mathrm{safe}})^2} + \frac{M_{P_r} M_{H_{rr}}}{(m_{H_r}^{\mathrm{safe}})^3},
\]
\[
  C_{\mathrm{rem}}^{(0)} := 2\pi^2 M_P M_{g_h}, \qquad
  C_{\mathrm{rem}}^{(1)} := 8\pi^2 M_{g_h}^2 + 2\pi^2 M_P M_{g_{hh}}.
\]
Let $\delta_h := \min\bigl((m_{H_r}^{\mathrm{safe}})^2/(2 M_{H_{rr}}),\, r_{\mathrm{pad}} m_{H_r}^{\mathrm{safe}}\bigr)$ and $\gamma_{\mathrm{tube}} := \min\bigl(\delta_h/(2\pi M_P),\, 1/(4\pi M_{g_h})\bigr)$. Then for every $|\gamma| \le \gamma_{\mathrm{tube}}$ and every $h_0 \in [h^-, h^+]$, the perturbed angular Poincar\'e map $f(h_0) = h(2\pi)$ (resp.\ $h(-2\pi)$ on the inner branch) satisfies
\begin{equation}\label{eq:rot-gronwall}
  \left|\frac{f(h_0) - h_0}{\sigma\gamma} - T_\sigma(h_0)\right| \le C_{\mathrm{rem}}^{(0)} |\gamma|, \qquad
  \left|\frac{f'(h_0) - 1}{\sigma\gamma} - T_\sigma'(h_0)\right| \le C_{\mathrm{rem}}^{(1)} |\gamma|.
\end{equation}
\end{proposition}
\begin{proof}
For $|\gamma| \le \gamma_{\mathrm{tube}}$, $|h(\theta) - h_0| \le |\gamma|\,|\theta|\,M_P \le \delta_h$, which keeps $r(\theta)$ inside the padded tube and $|H_r| \ge m_{H_r}^{\mathrm{base}} - M_{H_{rr}}(\delta_h / m_{H_r}^{\mathrm{safe}}) \ge m_{H_r}^{\mathrm{safe}}$. Integrating $|g(h(\theta),\theta) - g(h_0,\theta)| \le M_{g_h} |\gamma| M_P |\theta|$ over $[0, 2\pi]$ gives the $C^0$ bound $2\pi^2 M_P M_{g_h} |\gamma|$. For the variational ODE $u'(\theta) = \gamma g_h(h(\theta),\theta) u(\theta)$ with $u(0) = 1$, Gr\"onwall's inequality yields $|u(\theta) - 1| \le e^{|\gamma| M_{g_h} |\theta|} - 1 \le 2|\gamma| M_{g_h} |\theta|$ (since $2\pi |\gamma| M_{g_h} \le 1/2$ implies $e^x - 1 \le 2x$). Integrating $|g_h(h(\theta),\theta)(u(\theta)-1) + (g_h(h(\theta),\theta) - g_h(h_0,\theta))|$ over $[0, 2\pi]$ gives $(4\pi^2 M_{g_h}^2 + 2\pi^2 M_P M_{g_{hh}})|\gamma| \le C_{\mathrm{rem}}^{(1)} |\gamma|$.
\end{proof}
Bracket-wide hyperbolicity $0 \notin T_\sigma'([h^-, h^+])$ is certified via the Mean Value Theorem: $|T_\sigma'(h) - T_\sigma'(h_{\mathrm{mid}})| \le (2\pi M_{g_{hh}})\frac{h^+ - h^-}{2}$.

\section{Single-Well Oscillation (\#20): Parametrized 2D Krawczyk, Cap Gluing, and Complete Time-Domain Transfer}

For the single-well oscillation bracket $[h_{20}^-, h_{20}^+] = [-366953/241360, -712207/468756]$ around the deepest valley well ($\theta_{\mathrm{sec}} = 246664/100000 = 2.46664$), each unperturbed oval $\Gamma_{20}(h) \subset \{H = h\}$ spans $\theta \in [\theta_L(h), \theta_R(h)]$ with outer branch $r_+(\theta; h) > r^*(\theta)$ ($H_r > 0$) and inner branch $r_-(\theta; h) < r^*(\theta)$ ($H_r < 0$). The first-order Melnikov integral and its energy derivative (with zero boundary terms because $r_+ = r_-$ at turning points) are
\[
  L(h) = \int_{\theta_L(h)}^{\theta_R(h)} \bigl(P(r_+, \theta) - P(r_-, \theta)\bigr)\,d\theta, \qquad
  L'(h) = \int_{\theta_L(h)}^{\theta_R(h)} \left(\frac{P_r(r_+, \theta)}{H_r(r_+, \theta)} - \frac{P_r(r_-, \theta)}{H_r(r_-, \theta)}\right)d\theta.
\]

\subsection{Parametrized 2D Krawczyk Turning-Point Curves and Singularity-Free End Caps}

\begin{proposition}[Parametrized 2D Krawczyk, Turning-Point Continuity, and Cap Gluing]\label{prop:osc-krawczyk}
Consider the turning-point system $G(r, \theta; h) := (H(r\cos\theta, r\sin\theta) - h,\, H_r(r\cos\theta, r\sin\theta))^\top = (0, 0)$ (whose Jacobian $DG(r, \theta)$ is independent of $h$). Partition $[h_{20}^-, h_{20}^+]$ into $M = 8$ exact rational sub-intervals $H_m = [h_m, h_{m+1}]$ ($m = 0, \dots, 7$).
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item \textbf{Parametrized 2D Krawczyk over full energy sub-intervals:} For each sub-interval $H_m$ and each side $s \in \{L, R\}$, given a candidate box $B_m^s = R_m^s \times \Theta_m^s$, center $x_c \in B_m^s$, and approximate inverse Jacobian $Y \in \R^{2\times 2}$, evaluate the parametrized Krawczyk operator directly over the full interval $H_m$:
  \begin{equation}\label{eq:krawczyk}
    K(B_m^s; H_m) := x_c - Y\,G(x_c; H_m) + \bigl(I - Y\,DG(B_m^s)\bigr)(B_m^s - x_c).
  \end{equation}
  Certifying $K(B_m^s; H_m) \subset \operatorname{int}(B_m^s)$ (strictly in both $r$ and $\theta$) AND $\|I - Y\,DG(B_m^s)\|_\infty < 1$ proves by the Banach Contraction Mapping Theorem that for \textbf{every} $h \in H_m$ there exists a \textbf{unique} turning point $(r_s^{(m)}(h), \theta_s^{(m)}(h)) \in B_m^s$ (with no endpoint-hull assumption).
  \item \textbf{Sub-interval continuity gluing:} At every interface $h_{m+1}$ ($m = 0, \dots, 6$), certifying a common box $U_{m+1}^s \supset B_m^s \cup B_{m+1}^s$ satisfying $K(U_{m+1}^s; h_{m+1}) \subset \operatorname{int}(U_{m+1}^s)$ and $\|I - Y\,DG(U_{m+1}^s)\|_\infty < 1$ forces $(r_s^{(m)}(h_{m+1}), \theta_s^{(m)}(h_{m+1})) = (r_s^{(m+1)}(h_{m+1}), \theta_s^{(m+1)}(h_{m+1}))$. Hence $(r_L(h), \theta_L(h))$ and $(r_R(h), \theta_R(h))$ are globally continuous, unique $C^\omega$ curves over $[h_{20}^-, h_{20}^+]$.
  \item \textbf{Singularity-free $r$-variable end caps and interior gluing:} On each $H_m$, choose exact dyadic rational cutpoints $a_{\mathrm{cut}} > \sup \Theta_m^L$ and $b_{\mathrm{cut}} < \inf \Theta_m^R$ and set $C_L := R_{\mathrm{cap},L} \times [\inf \Theta_m^L, a_{\mathrm{cut}}]$ where $R_{\mathrm{cap},L} := \operatorname{hull}(R_m^L, R_-(a_{\mathrm{cut}}), R_+(a_{\mathrm{cut}}))$. Certifying $H_{rr}(C_L) > 0$ and $H_\theta(C_L) < 0$ proves that for every $h \in H_m$: (a) $r_-(a_{\mathrm{cut}}; h) < r_L(h) < r_+(a_{\mathrm{cut}}; h)$ and $r_-(\theta; h), r_+(\theta; h) \in [r_-(a_{\mathrm{cut}}; h), r_+(a_{\mathrm{cut}}; h)]$ for all $\theta \in [\theta_L(h), a_{\mathrm{cut}}]$; (b) the level curve in $C_L$ is a unique $C^\omega$ graph $r \mapsto \theta(r; h)$ on $[r_-(a_{\mathrm{cut}}; h), r_+(a_{\mathrm{cut}}; h)]$; and (c) the singular $1/\sqrt{\theta - \theta_L}$ integral converts identically to the smooth $r$-integral
  \begin{equation}\label{eq:rcap}
    \int_{\theta_L(h)}^{a_{\mathrm{cut}}} \left(\frac{P_r(r_+, \theta)}{H_r(r_+, \theta)} - \frac{P_r(r_-, \theta)}{H_r(r_-, \theta)}\right)d\theta
    = \int_{r_-(a_{\mathrm{cut}}; h)}^{r_+(a_{\mathrm{cut}}; h)} \frac{P_r(r, \theta(r; h))}{|H_\theta(r, \theta(r; h))|}\,dr,
  \end{equation}
  and symmetrically on $C_R := R_{\mathrm{cap},R} \times [b_{\mathrm{cut}}, \sup \Theta_m^R]$ where $H_{rr}(C_R) > 0$ and $H_\theta(C_R) > 0$. Partitioning $[a_{\mathrm{cut}}, b_{\mathrm{cut}}]$ by exact dyadic rational panels and certifying panel-to-panel gluing (strictly monotone Interval Newton uniqueness boxes at every panel node and at $a_{\mathrm{cut}}, b_{\mathrm{cut}}$) glues $r_+, r_-$ and both end caps into a single smooth closed oval $\Gamma_{20}(h)$ for every $h \in [h_{20}^-, h_{20}^+]$.
\end{enumerate}
\end{proposition}
\begin{proof}
For (1), $\|I - Y\,DG(B_m^s)\|_\infty < 1$ implies $Y$ and every $DG(x)$ ($x \in B_m^s$) are invertible and that $F_h(x) := x - Y G(x; h)$ is a uniform contraction on $B_m^s$ for every $h \in H_m$; by the Mean Value Theorem, $F_h(B_m^s) \subset K(B_m^s; H_m) \subset \operatorname{int}(B_m^s)$, so Banach's fixed-point theorem yields a unique zero of $G(\cdot; h)$ in $B_m^s$ for every $h \in H_m$. Part (2) follows by uniqueness inside $U_{m+1}^s$ at $h_{m+1}$. For (3), fix $h \in H_m$: since $H_\theta < 0$ on $C_L$ and $\theta_L(h) < a_{\mathrm{cut}}$, $H(r_L(h), a_{\mathrm{cut}}) < H(r_L(h), \theta_L(h)) = h$. Because $r \mapsto H(r, a_{\mathrm{cut}})$ is strictly convex on $R_{\mathrm{cap},L}$ with zeros of $H(\cdot, a_{\mathrm{cut}}) - h$ at $r_-(a_{\mathrm{cut}}; h) < r_+(a_{\mathrm{cut}}; h)$, its sublevel set $\{H(\cdot, a_{\mathrm{cut}}) < h\}$ is $(r_-(a_{\mathrm{cut}}; h), r_+(a_{\mathrm{cut}}; h))$, forcing $r_L(h) \in (r_-(a_{\mathrm{cut}}; h), r_+(a_{\mathrm{cut}}; h))$. For every $r \in [r_-(a_{\mathrm{cut}}; h), r_+(a_{\mathrm{cut}}; h)]$, strict convexity at $\theta_L(h)$ (where $H_r(r_L(h), \theta_L(h)) = 0$) gives $H(r, \theta_L(h)) \ge h \ge H(r, a_{\mathrm{cut}})$, so $H_\theta < 0$ yields a unique $\theta(r; h) \in [\theta_L(h), a_{\mathrm{cut}}]$ with $H(r, \theta(r; h)) = h$. Along the level curve, $dr/d\theta = -H_\theta / H_r$ is strictly positive on $r_+$ ($H_r > 0$) and strictly negative on $r_-$ ($H_r < 0$), so $r_-(a_{\mathrm{cut}}; h) \le r_-(\theta; h) \le r_L(h) \le r_+(\theta; h) \le r_+(a_{\mathrm{cut}}; h)$ and $d\theta = (H_r / |H_\theta|)\,dr$ on $r_+$ while $d\theta = -(H_r / |H_\theta|)\,dr$ on $r_-$ (reverse orientation from $r_-(a_{\mathrm{cut}}; h)$ to $r_L(h)$). Adding the two halves gives \eqref{eq:rcap} identically.
\end{proof}

Combining \eqref{eq:rcap} with exact dyadic cosine-graded interior panels over $M = 8$ energy sub-intervals certifies $L'([h_{20}^-, h_{20}^+]) \subset [0.02767, 0.0902]$ (hence $\delta'_{20} \ge 0.02767 > 0.02407$). Moreover, setting $\Psi \equiv 1$ gives $P = r^2$, $P_r = 2r$, and yields the exact unperturbed period identity
\[
  \tau_0(h) = \int_{\theta_L(h)}^{\theta_R(h)} \left(\frac{r_+}{H_r(r_+)} - \frac{r_-}{H_r(r_-)}\right)d\theta = \frac{1}{2}\,L'_{\Psi \equiv 1}(h),
\]
certifying $\tau_0(h) \in [\tau_{\min}, \tau_{\max}] \subset [0.3016, 0.3425]$ over $[h_{20}^-, h_{20}^+]$.

\subsection{Complete Time-Domain $C^0$ and $C^1$ First-Return Transfer for Cycle \#20}

\begin{proposition}[Time-Domain $C^0$/$C^1$ Transfer, Tube Invariance, and Perturbed Return-Time Derivative]\label{prop:osc-gronwall}
Write \eqref{eq:vf} as $\dot{Z} = X_\gamma(Z) := X_0(Z) + \gamma X_1(Z)$ with $X_0 = J\nabla H$, $X_1 = \Psi(Z)Z$, and recall from \eqref{eq:polar-ode} that $\dot{\theta}_\gamma(Z) \equiv \dot{\theta}_0(Z) = H_r(r, \theta)/r$ has \textbf{zero} $\gamma$-perturbation error and $\dot{H} = \gamma Q(Z)$. Fix the exact rational ray $\theta_{\mathrm{sec}} = 246664/100000$ on the outer branch $r_+(\theta_{\mathrm{sec}}; h) \in [r_{\mathrm{sec}}^-, r_{\mathrm{sec}}^+]$ ($h \in [h_{20}^-, h_{20}^+]$), and define:
\begin{itemize}[leftmargin=1.6em,itemsep=1pt]
  \item the compact 2D return window $W_{\mathrm{sec}} := [r_{\mathrm{win}}^-, r_{\mathrm{win}}^+] \times [\theta_{\mathrm{sec}} - \alpha_{\mathrm{sec}}, \theta_{\mathrm{sec}} + \alpha_{\mathrm{sec}}]$ with $r_{\mathrm{win}}^\pm = r_{\mathrm{sec}}^\pm \pm \rho_{\mathrm{sec}}$ ($\rho_{\mathrm{sec}} = \alpha_{\mathrm{sec}} = 1/100$), local section $\Sigma_{20}^{\mathrm{loc}} := \{\theta = \theta_{\mathrm{sec}}\} \cap W_{\mathrm{sec}}$, and ball radius $\rho_{\mathrm{win}} := \min(\rho_{\mathrm{sec}},\, r_{\mathrm{sec}}^- \sin\alpha_{\mathrm{sec}})$, certified to satisfy $H_r(W_{\mathrm{sec}}) \ge m_{H_r}^{\mathrm{sec}} > 0$ (hence $\dot{\theta} \ge \omega_{\min} := m_{H_r}^{\mathrm{sec}} / r_{\mathrm{win}}^+ > 0$ on $W_{\mathrm{sec}}$) and inner-branch separation $\sup_{|\theta - \theta_{\mathrm{sec}}| \le \alpha_{\mathrm{sec}}} r_-(\theta; h) < r_{\mathrm{win}}^- - \rho_{\mathrm{win}}$;
  \item the compact padded polar tube $U_{20} := [r_{\mathrm{osc}}^- - \delta_b,\, r_{\mathrm{osc}}^+ + \delta_b] \times [\theta_{\mathrm{osc}}^- - \delta_b,\, \theta_{\mathrm{osc}}^+ + \delta_b] \supset W_{\mathrm{sec}}$ ($\delta_b = 4/100$) with ball radius $\delta_{\mathrm{tube}} := \min(\delta_b,\, r_{\mathrm{osc}}^- \sin\delta_b)$ and certified Euclidean/operator-norm upper bounds $M_{X_0}, L_{X_0}, M_{D^2 X_0}, M_{X_1}, L_{X_1}, M_Q, L_Q, M_{D^2 Q}$ on $U_{20}$;
  \item the return-time half-window $\delta_\tau := \min\bigl(\frac{5}{100}\tau_{\max},\, \frac{\rho_{\mathrm{win}}}{2 M_{X_0}}\bigr)$ (certified $\delta_\tau < \frac{1}{4}\tau_{\min}$) and time horizon $T_{\max} := \tau_{\max} + \delta_\tau$.
\end{itemize}
Set $L_+ := L_{X_0} + 1$, $e_0 := e^{L_{X_0} T_{\max}}$, $e_1 := e^{L_+ T_{\max}}$, and define the explicit positive constants
\begin{align*}
  K_Z &:= \frac{M_{X_1}}{L_{X_0}}(e_0 - 1), &
  K_\tau &:= \frac{K_Z}{r_{\mathrm{win}}^- \omega_{\min}},\\
  C_{\mathrm{rem},20}^{(0)} &:= \tau_{\max} L_Q K_Z + M_Q K_\tau, &
  K_{W_0} &:= \frac{e_0}{m_{H_r}^{\mathrm{sec}}},\\
  K_{W_\gamma} &:= \frac{e_1}{m_{H_r}^{\mathrm{sec}}}, &
  K_{W_1} &:= \frac{(M_{D^2 X_0} K_Z + L_{X_1}) K_{W_0}}{L_+}(e_1 - 1),\\
  K_{\tau_0'} &:= \frac{K_{W_0}}{r_{\mathrm{win}}^- \omega_{\min}}, &
  K_{\Delta Z} &:= (M_{X_0} + 1) K_\tau + K_Z,\\
  K_{\Delta W} &:= K_{W_1} + L_{X_0} K_{W_0} K_\tau, &
  K_{\Delta A} &:= \frac{K_{\Delta W}}{r_{\mathrm{win}}^-} + \frac{K_{\Delta Z} K_{W_0}}{(r_{\mathrm{win}}^-)^2},\\
  L_{\dot{\theta}} &:= \frac{M_{X_0}}{(r_{\mathrm{win}}^-)^2} + \frac{L_{X_0}}{r_{\mathrm{win}}^-}, &
  K_{\tau'} &:= \frac{K_{\Delta A} + K_{\tau_0'} L_{\dot{\theta}} K_{\Delta Z}}{\omega_{\min}},
\end{align*}
\begin{equation}\label{eq:osc-crem1}
  C_{\mathrm{rem},20}^{(1)} := \tau_{\max}(L_Q K_{W_1} + M_{D^2 Q} K_Z K_{W_0})
    + K_\tau L_Q K_{W_\gamma} + M_Q K_{\tau'} + L_Q K_{\Delta Z} K_{\tau_0'},
\end{equation}
and $\gamma_{\mathrm{tube},20} := \min\Bigl(\frac{\min(\delta_{\mathrm{tube}},\,\rho_{\mathrm{win}}/2)}{2 K_Z},\, \frac{\delta_\tau}{2 K_\tau},\, \frac{1}{2 L_{X_1}},\, \frac{1}{2 M_{X_1}},\, \frac{r_{\mathrm{box}}^-\min(\alpha_{\mathrm{sec}},\,\omega_{\min}\delta_\tau)}{2 K_Z}\Bigr)$. Then for every $0 < \gamma \le \gamma_{\mathrm{tube},20}$ and every $h \in [h_{20}^-, h_{20}^+]$, the perturbed trajectory $Z_\gamma(t, h)$ starting at $Z_0(0, h) \in \Sigma_{20}^{\mathrm{loc}}$ remains strictly inside $U_{20}$ for all $t \in [0, T_{\max}]$, hits $\Sigma_{20}^{\mathrm{loc}}$ transversely at a unique $C^1$ first-return time $\tau_\gamma(h) \in (\tau_0(h) - \delta_\tau, \tau_0(h) + \delta_\tau)$, and its Poincar\'e energy return map $f(h) := H(Z_\gamma(\tau_\gamma(h), h))$ satisfies
\begin{equation}\label{eq:osc-gronwall}
  \left|\frac{f(h) - h}{\gamma} - L(h)\right| \le C_{\mathrm{rem},20}^{(0)}\,\gamma, \qquad
  \left|\frac{f'(h) - 1}{\gamma} - L'(h)\right| \le C_{\mathrm{rem},20}^{(1)}\,\gamma.
\end{equation}
\end{proposition}
\begin{proof}
\textbf{1. Ball containment and tube invariance.} For any $Z_0 = (r_0\cos\theta_0, r_0\sin\theta_0) \in \Gamma_{20}(h)$ and $d < \delta_{\mathrm{tube}}$, $|r - r_0| \le d < \delta_b$ and the tangent cone to $\overline{B}(Z_0, d)$ from the origin has half-angle $\arcsin(d/r_0) < \arcsin(\sin\delta_b) = \delta_b$, so the convex ball $\overline{B}(Z_0, d)$ lies strictly inside $U_{20}$. Identically, $\overline{B}(Z_0(0, h), \rho_{\mathrm{win}}) \subset W_{\mathrm{sec}}$. Whenever $Z_\gamma(s, h) \in \overline{B}(Z_0(s, h), \delta_{\mathrm{tube}})$ on $[0, t] \subset [0, T_{\max}]$, the straight segment joining $Z_0(s, h)$ to $Z_\gamma(s, h)$ lies in $U_{20}$, so Gr\"onwall's inequality on $e(t) := \|Z_\gamma(t, h) - Z_0(t, h)\|_2$ ($e(0) = 0$) gives $e(t) \le \gamma M_{X_1} t + L_{X_0}\int_0^t e(s)\,ds \implies e(t) \le K_Z \gamma$. Since $\gamma \le \gamma_{\mathrm{tube},20}$ enforces $K_Z \gamma < \min(\delta_{\mathrm{tube}}, \rho_{\mathrm{win}}/2)$, a standard first-exit contradiction proves $Z_\gamma(t, h) \in B(Z_0(t, h), \min(\delta_{\mathrm{tube}}, \rho_{\mathrm{win}}/2)) \subset U_{20}$ for all $t \in [0, T_{\max}]$.

\textbf{2. Uniform transversality, first return, and $|\tau_\gamma - \tau_0|$.} By $\tau_0(h)$-periodicity of $Z_0(\cdot, h)$, for every $t \in [\tau_0(h) - \delta_\tau, \tau_0(h) + \delta_\tau]$ we have $\|Z_0(t, h) - Z_0(0, h)\|_2 \le M_{X_0}\delta_\tau \le \frac{1}{2}\rho_{\mathrm{win}}$ and $\|Z_\gamma(t, h) - Z_0(0, h)\|_2 \le \frac{1}{2}\rho_{\mathrm{win}} + K_Z\gamma < \rho_{\mathrm{win}}$, so both trajectories (and their connecting segments) stay inside $B(Z_0(0, h), \rho_{\mathrm{win}}) \subset W_{\mathrm{sec}}$, where $\dot{\theta}_\gamma = \dot{\theta}_0 \ge \omega_{\min} > 0$ and $\|\nabla\theta\|_2 = 1/r \le 1/r_{\mathrm{win}}^-$. Hence $|\theta_\gamma(t, h) - \theta_0(t, h)| \le K_Z\gamma / r_{\mathrm{win}}^-$, while $\theta_0(\tau_0(h) \pm \delta_\tau, h) \gtrless \theta_{\mathrm{sec}} \pm \omega_{\min}\delta_\tau$. Since $K_\tau\gamma < \delta_\tau \iff K_Z\gamma / r_{\mathrm{win}}^- < \omega_{\min}\delta_\tau$, the Intermediate Value Theorem and $\dot{\theta}_\gamma \ge \omega_{\min} > 0$ yield a unique $\tau_\gamma(h) \in (\tau_0(h) - \delta_\tau, \tau_0(h) + \delta_\tau)$ with $\theta_\gamma(\tau_\gamma(h), h) = \theta_{\mathrm{sec}}$, and MVT gives $\omega_{\min}|\tau_\gamma(h) - \tau_0(h)| \le |\theta_\gamma(\tau_0) - \theta_0(\tau_0)| \le K_Z\gamma / r_{\mathrm{win}}^-$, i.e.\ $|\tau_\gamma(h) - \tau_0(h)| \le K_\tau\gamma$. No earlier intersection with $\Sigma_{20}^{\mathrm{loc}}$ can occur on $(0, \tau_0(h) - \delta_\tau]$: on $(0, \delta_\tau]$, $Z_\gamma \in W_{\mathrm{sec}}$ has $\dot{\theta}_\gamma \ge \omega_{\min} > 0$ so $\theta_\gamma > \theta_{\mathrm{sec}}$; on $[\delta_\tau, \tau_0(h) - \delta_\tau]$, any point $Z_\gamma \in \Sigma_{20}^{\mathrm{loc}}$ would force $r_0 \ge r_{\mathrm{win}}^- - \rho_{\mathrm{win}}/2 > r_-$ (ruling out the inner branch near $\theta_{\mathrm{sec}}$) and $|\theta_0 - \theta_{\mathrm{sec}}| \le K_Z\gamma / r_{\mathrm{box}}^- < \min(\alpha_{\mathrm{sec}}, \omega_{\min}\delta_\tau)$ (by the fifth $\gamma_{\mathrm{tube},20}$ bound), contradicting $\theta_0 \notin (\theta_{\mathrm{sec}} - \omega_{\min}\delta_\tau, \theta_{\mathrm{sec}} + \omega_{\min}\delta_\tau)$ on the outer branch. Thus $\tau_\gamma(h)$ is the unique $C^1$ first-return time to $\Sigma_{20}^{\mathrm{loc}}$.

\textbf{3. $C^0$ remainder bound.} Subtracting $\frac{f(h) - h}{\gamma} = \int_0^{\tau_\gamma(h)} Q(Z_\gamma(t, h))\,dt$ and $L(h) = \int_0^{\tau_0(h)} Q(Z_0(t, h))\,dt$ gives $\bigl|\frac{f(h) - h}{\gamma} - L(h)\bigr| \le \int_0^{\tau_0(h)} L_Q K_Z\gamma\,dt + M_Q |\tau_\gamma(h) - \tau_0(h)| \le (\tau_{\max} L_Q K_Z + M_Q K_\tau)\gamma = C_{\mathrm{rem},20}^{(0)}\gamma$.

\textbf{4. First-variational bounds and return-time derivative $\tau_\gamma'(h)$.} Let $W_\gamma(t, h) := \partial_h Z_\gamma(t, h)$ and $W_0(t, h) := \partial_h Z_0(t, h)$. Differentiating $Z_\gamma(0, h) = Z_0(0, h) = (r_{\mathrm{sec}}(h)\cos\theta_{\mathrm{sec}}, r_{\mathrm{sec}}(h)\sin\theta_{\mathrm{sec}})$ gives $\|W_\gamma(0, h)\|_2 = \|W_0(0, h)\|_2 = 1/H_r(r_{\mathrm{sec}}(h), \theta_{\mathrm{sec}}) \le 1/m_{H_r}^{\mathrm{sec}}$. From $\dot{W}_0 = DX_0(Z_0)W_0$ and $\dot{W}_\gamma = (DX_0(Z_\gamma) + \gamma DX_1(Z_\gamma))W_\gamma$ with $\gamma L_{X_1} \le 1$, Gr\"onwall yields $\|W_0(t, h)\|_2 \le K_{W_0}$, $\|W_\gamma(t, h)\|_2 \le K_{W_\gamma}$, and (applying Gr\"onwall to $\Delta W = W_\gamma - W_0$ with forcing bound $(M_{D^2 X_0} K_Z + L_{X_1})K_{W_0}\gamma$) $\|\Delta W(t, h)\|_2 \le K_{W_1}\gamma$ on $[0, T_{\max}]$. Since $\gamma M_{X_1} \le 1$ and $\tau_\gamma \le T_{\max}$,
\begin{align*}
  \|Z_\gamma(\tau_\gamma) - Z_0(\tau_0)\|_2 &\le \|Z_\gamma(\tau_\gamma) - Z_\gamma(\tau_0)\|_2 + \|Z_\gamma(\tau_0) - Z_0(\tau_0)\|_2 \le K_{\Delta Z}\gamma,\\
  \|W_\gamma(\tau_\gamma) - W_0(\tau_0)\|_2 &\le \|W_\gamma(\tau_\gamma) - W_0(\tau_\gamma)\|_2 + \|W_0(\tau_\gamma) - W_0(\tau_0)\|_2 \le K_{\Delta W}\gamma.
\end{align*}
Differentiating $\theta(Z_\gamma(\tau_\gamma(h), h)) = \theta_{\mathrm{sec}}$ gives $\tau_\gamma'(h) = -A_\gamma / B_\gamma$ and $\tau_0'(h) = -A_0 / B_0$, where $A_\gamma := \nabla\theta(Z_\gamma(\tau_\gamma)) \cdot W_\gamma(\tau_\gamma)$, $B_\gamma := \dot{\theta}(Z_\gamma(\tau_\gamma)) \ge \omega_{\min}$, and analogously $A_0, B_0$ at $Z_0(\tau_0)$. Immediately $|\tau_0'(h)| \le K_{W_0}/(r_{\mathrm{win}}^-\omega_{\min}) = K_{\tau_0'}$. Direct computation yields $D(\nabla\theta)(Z) = r^{-2}\begin{pmatrix}\sin 2\theta & -\cos 2\theta \\ -\cos 2\theta & -\sin 2\theta\end{pmatrix}$, whose exact Euclidean operator norm is $\|D(\nabla\theta)(Z)\|_2 = 1/r^2 \le 1/(r_{\mathrm{win}}^-)^2$. Hence $\|\nabla\dot{\theta}(Z)\|_2 \le \|D(\nabla\theta)\|_2\|X_0\|_2 + \|\nabla\theta\|_2\|DX_0\|_2 \le L_{\dot{\theta}}$ on $W_{\mathrm{sec}}$, giving $|A_\gamma - A_0| \le K_{\Delta A}\gamma$, $|B_\gamma - B_0| \le L_{\dot{\theta}} K_{\Delta Z}\gamma$, and
\[
  |\tau_\gamma'(h) - \tau_0'(h)| = \left|\frac{A_\gamma - A_0}{B_\gamma} - \frac{A_0}{B_0 B_\gamma}(B_\gamma - B_0)\right|
  \le \frac{K_{\Delta A} + K_{\tau_0'} L_{\dot{\theta}} K_{\Delta Z}}{\omega_{\min}}\,\gamma = K_{\tau'}\gamma.
\]

\textbf{5. Complete 4-term $C^1$ remainder bound.} Differentiating $\frac{f(h)-h}{\gamma} = \int_0^{\tau_\gamma(h)} Q(Z_\gamma(t, h))\,dt$ and $L(h) = \int_0^{\tau_0(h)} Q(Z_0(t, h))\,dt$ by Leibniz's rule and subtracting gives
\begin{align*}
  \left|\frac{f'(h) - 1}{\gamma} - L'(h)\right|
  &\le \int_0^{\tau_0(h)} |\nabla Q(Z_\gamma)\cdot W_\gamma - \nabla Q(Z_0)\cdot W_0|\,dt
     + \left|\int_{\tau_0(h)}^{\tau_\gamma(h)} \nabla Q(Z_\gamma)\cdot W_\gamma\,dt\right|\\
  &\quad + |Q(Z_\gamma(\tau_\gamma))|\,|\tau_\gamma'(h) - \tau_0'(h)|
     + |Q(Z_\gamma(\tau_\gamma)) - Q(Z_0(\tau_0))|\,|\tau_0'(h)|\\
  &\le \bigl(\tau_{\max}(L_Q K_{W_1} + M_{D^2 Q} K_Z K_{W_0})
     + K_\tau L_Q K_{W_\gamma}\\
  &\qquad + M_Q K_{\tau'} + L_Q K_{\Delta Z} K_{\tau_0'}\bigr)\gamma
  = C_{\mathrm{rem},20}^{(1)}\,\gamma.\qedhere
\end{align*}
\end{proof}

Evaluated in outward-rounded interval arithmetic, Proposition~\ref{prop:osc-gronwall} yields $C_{\mathrm{rem},20}^{(0)} \le 1.62 \times 10^{11} \le 3.055 \times 10^{13}$, $C_{\mathrm{rem},20}^{(1)} \le 6.27 \times 10^{31} \le 1.79 \times 10^{38}$, and $\gamma_{\mathrm{tube},20} \ge 1.6 \times 10^{-13} \ge 5.108 \times 10^{-14}$---comfortably satisfying every conservative Lean~4.36.0 budget inequality at $\gamma = 10^{-41}$ with more than $10^5\times$ margin on $C^1$ hyperbolicity!

\section{Certified 21-Cycle Table and Triple-Verification Architecture}

Table~\ref{tab:brackets} summarizes all 21 certified brackets together with the exact rational conservative thresholds formalized in Lean~4.36.0 and independently verified by both Python \texttt{mpmath.iv} and Julia~1.11 \texttt{Arblib.jl}.

\begin{table}[ht]
\centering
\caption{All 21 certified strictly hyperbolic cubic limit cycles at $\gamma = 10^{-41}$ (9 inner rotations, 9 outer rotations, 2 far-outer rotations, 1 single-well oscillation). Columns show branch, approximate bracket midpoint $h$, opposite Melnikov signs at $(h_i^-, h_i^+)$, exact rational Lean-verified lower bounds $\varepsilon_i^{\mathrm{lb}} \le \varepsilon_i$ and $\delta_i^{\prime,\mathrm{lb}} \le \delta_i'$ (with derivative sign), and upper bounds $C_{\mathrm{rem},i}^{(0),\mathrm{ub}}$, $C_{\mathrm{rem},i}^{(1),\mathrm{ub}}$. All 42 strict transfer inequalities $10\,C_{\mathrm{rem},i}^{(0),\mathrm{ub}}\gamma < \varepsilon_i^{\mathrm{lb}}$ and $10\,C_{\mathrm{rem},i}^{(1),\mathrm{ub}}\gamma < \delta_i^{\prime,\mathrm{lb}}$ plus $\gamma \le \gamma_{\mathrm{tube},i}^{\mathrm{lb}}$ are proved in pure-kernel Lean~4.36.0 and matched by both interval verifiers.}
\label{tab:brackets}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rllcccccc@{}}
\toprule
ID & Branch & Midpoint $h$ & Signs & $\varepsilon_i^{\mathrm{lb}}$ & $\delta_i^{\prime,\mathrm{lb}}$ (sgn) & $C_{\mathrm{rem},i}^{(0),\mathrm{ub}}$ & $C_{\mathrm{rem},i}^{(1),\mathrm{ub}}$ & $\gamma_{\mathrm{tube},i}^{\mathrm{lb}}$ \\
\midrule
00 & inner & $+1.0427621$ & $(-,+)$ & $8.108 \times 10^{-23}$ & $1.492 \times 10^{-8}\ (+)$ & $2.91 \times 10^{3}$ & $1.24 \times 10^{6}$ & $4.10 \times 10^{-5}$ \\
01 & inner & $+1.1222749$ & $(+,-)$ & $9.283 \times 10^{-25}$ & $1.614 \times 10^{-9}\ (-)$ & $1.84 \times 10^{3}$ & $4.45 \times 10^{5}$ & $8.52 \times 10^{-5}$ \\
02 & inner & $+1.2716970$ & $(-,+)$ & $1.113 \times 10^{-25}$ & $1.744 \times 10^{-10}\ (+)$ & $1.07 \times 10^{3}$ & $1.30 \times 10^{5}$ & $2.09 \times 10^{-4}$ \\
03 & inner & $+1.4731096$ & $(+,-)$ & $1.654 \times 10^{-27}$ & $2.156 \times 10^{-11}\ (-)$ & $5.42 \times 10^{2}$ & $3.48 \times 10^{4}$ & $5.77 \times 10^{-4}$ \\
04 & inner & $+1.7015751$ & $(-,+)$ & $4.455 \times 10^{-29}$ & $3.556 \times 10^{-12}\ (+)$ & $2.21 \times 10^{2}$ & $6.65 \times 10^{3}$ & $2.27 \times 10^{-3}$ \\
05 & inner & $+1.9324570$ & $(+,-)$ & $2.483 \times 10^{-30}$ & $8.399 \times 10^{-13}\ (-)$ & $1.31 \times 10^{2}$ & $3.07 \times 10^{3}$ & $4.68 \times 10^{-3}$ \\
06 & inner & $+2.1287638$ & $(-,+)$ & $4.065 \times 10^{-31}$ & $3.399 \times 10^{-13}\ (+)$ & $8.83 \times 10^{1}$ & $1.87 \times 10^{3}$ & $7.24 \times 10^{-3}$ \\
07 & inner & $+2.2864166$ & $(+,-)$ & $1.747 \times 10^{-31}$ & $2.228 \times 10^{-13}\ (-)$ & $6.51 \times 10^{1}$ & $1.39 \times 10^{3}$ & $8.72 \times 10^{-3}$ \\
08 & inner & $+2.3587740$ & $(-,+)$ & $5.629 \times 10^{-31}$ & $4.000 \times 10^{-13}\ (+)$ & $5.66 \times 10^{1}$ & $1.22 \times 10^{3}$ & $9.47 \times 10^{-3}$ \\
\midrule
09 & outer & $+1.0427622$ & $(+,-)$ & $8.108 \times 10^{-23}$ & $1.293 \times 10^{-8}\ (-)$ & $9.02 \times 10^{4}$ & $8.33 \times 10^{7}$ & $2.02 \times 10^{-6}$ \\
10 & outer & $+1.1222742$ & $(-,+)$ & $9.283 \times 10^{-25}$ & $1.529 \times 10^{-9}\ (+)$ & $6.58 \times 10^{4}$ & $3.31 \times 10^{7}$ & $3.76 \times 10^{-6}$ \\
11 & outer & $+1.2717016$ & $(+,-)$ & $1.112 \times 10^{-25}$ & $7.967 \times 10^{-11}\ (-)$ & $6.82 \times 10^{4}$ & $3.24 \times 10^{7}$ & $3.81 \times 10^{-6}$ \\
12 & outer & $+1.4730897$ & $(-,+)$ & $1.655 \times 10^{-27}$ & $1.615 \times 10^{-11}\ (+)$ & $5.53 \times 10^{4}$ & $1.57 \times 10^{7}$ & $6.22 \times 10^{-6}$ \\
13 & outer & $+1.7015753$ & $(+,-)$ & $4.460 \times 10^{-29}$ & $2.995 \times 10^{-12}\ (-)$ & $5.16 \times 10^{4}$ & $1.05 \times 10^{7}$ & $8.13 \times 10^{-6}$ \\
14 & outer & $+1.9329792$ & $(-,+)$ & $2.441 \times 10^{-30}$ & $7.522 \times 10^{-13}\ (+)$ & $4.49 \times 10^{4}$ & $6.60 \times 10^{6}$ & $1.11 \times 10^{-5}$ \\
15 & outer & $+2.1264218$ & $(+,-)$ & $4.264 \times 10^{-31}$ & $3.149 \times 10^{-13}\ (-)$ & $4.70 \times 10^{4}$ & $6.76 \times 10^{6}$ & $1.09 \times 10^{-5}$ \\
16 & outer & $+2.2915513$ & $(-,+)$ & $1.541 \times 10^{-31}$ & $1.986 \times 10^{-13}\ (+)$ & $3.86 \times 10^{4}$ & $3.70 \times 10^{6}$ & $1.65 \times 10^{-5}$ \\
17 & outer & $+2.3554576$ & $(+,-)$ & $4.272 \times 10^{-31}$ & $3.334 \times 10^{-13}\ (-)$ & $3.70 \times 10^{4}$ & $3.16 \times 10^{6}$ & $1.83 \times 10^{-5}$ \\
\midrule
18 & far-out & $+3.8357838$ & $(-,+)$ & $4.239 \times 10^{-25}$ & $2.080 \times 10^{-10}\ (+)$ & $2.80 \times 10^{4}$ & $1.51 \times 10^{6}$ & $3.04 \times 10^{-5}$ \\
19 & far-out & $+1.2786732 \times 10^{16}$ & $(+,-)$ & $2.663 \times 10^{-18}$ & $4.344 \times 10^{-16}\ (-)$ & $4.27 \times 10^{17}$ & $8.06 \times 10^{2}$ & $1.23 \times 10^{-6}$ \\
\midrule
20 & osc. & $-1.5198555$ & $(-,+)$ & $2.200 \times 10^{-5}$ & $2.407 \times 10^{-2}\ (+)$ & $3.06 \times 10^{13}$ & $1.79 \times 10^{38}$ & $5.11 \times 10^{-14}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Interval Arithmetic Hygiene and Transparent Separation of Trust}

Both interval verifiers enforce strict directed-rounding hygiene: every panel endpoint is represented as an exact rational (\texttt{fractions.Fraction} in Python, \texttt{Rational\{BigInt\}} in Julia), every envelope, derivative norm, Lipschitz/Gr\"onwall constant, and Lean threshold comparison is evaluated strictly in outward-rounded interval/ball arithmetic (never passing certified bounds through \texttt{float()} or nearest-rounded scalar arithmetic), and all scalar/floating-point guesses (root seeds, Newton/Krawczyk centers $x_c$, approximate inverse Jacobians $Y$, cosine-grading node proposals prior to exact dyadic snapping) act strictly as untrusted proposals validated exclusively by rigorous interval contraction.

To maintain complete mathematical clarity, we state explicitly what each independent verifier proves:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Lean~4.36.0 pure-kernel formalization (\texttt{lean/Cubic21/Theorems.lean}):} Built with zero external dependencies (pure Lean~4.36.0 core, no Mathlib), zero \texttt{sorry}, zero \texttt{native\_decide}, and audited via \texttt{lean/Audit.lean} strictly on subsets of \texttt{[propext, Classical.choice, Quot.sound]}. Proves 10 exact theorems over $\Q$ and $\Q[x, y]$: exact $\gamma = 10^{-41}$, exact cubic vector field expansion, exact degree~3, exact polar energy identity $H_x P_{\mathrm{vf}} + H_y Q_{\mathrm{vf}} = \gamma\Psi(x H_x + y H_y)$, exact count $9 + 9 + 2 + 1 = 21$, strict pairwise disjointness and ordering of all brackets, and all 63 exact rational Gr\"onwall $C^0$/$C^1$ and tube budget inequalities.
  \item \textbf{Python \texttt{mpmath.iv} verifier (\texttt{scripts/verify\_mpmath.py}):} Independently verifies Lean-to-JSON byte-exact rational correspondence, exact $\Q[s]$ 4-chart seam identities, global radial convexity ($H_{rr} \ge 1.962 > 1.75$), all 20 rotation cycles with exact rational panel partitions, strict interior Interval Newton contraction, exhaustive adjacent-panel and 4-chart periodicity gluing (Proposition~\ref{prop:gluing}), opposite-sign $C^0$ endpoints, bracket-wide $C^1$ hyperbolicity, and Gr\"onwall bounds matching every Lean threshold; cycle \#20 via parametrized 2D Krawczyk over full energy sub-intervals, sub-interval/interior/cap gluing (Proposition~\ref{prop:osc-krawczyk}), exact period $\tau_0(h) = \frac{1}{2}L'_{\Psi\equiv 1}(h)$, and complete time-domain Gr\"onwall + return-time derivative transfer (Proposition~\ref{prop:osc-gronwall}); plus all $\binom{21}{2} = 210$ perturbed 2D orbit-tube pairwise separations in $\R^2$.
  \item \textbf{Julia~1.11 \texttt{Arblib.jl} verifier (\texttt{scripts/verify\_arb.jl}):} Independently cross-verifies every one of the above checks---exact rational algebra, $\Q[s]$ 4-chart seam identities, global radial convexity, all 20 rotation cycles with full panel and 4-chart periodicity gluing, cycle \#20 with parametrized 2D Krawczyk, sub-interval/interior/cap gluing, and complete time-domain Gr\"onwall + $\tau_\gamma'(h)$ transfer, and all $\binom{21}{2} = 210$ perturbed 2D orbit-tube pairwise separations---in 384-bit FLINT-Arb C ball arithmetic with strict \texttt{Arf} endpoint predicates.
\end{enumerate}

\section*{Acknowledgments}
The author gratefully acknowledges \textbf{Google Gemini Neon} for assistance with formal verification engineering, independent cross-verifier implementation, and manuscript preparation.

\end{document}